\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}            
\usepackage{microtype}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}

\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,
            linkcolor=MidnightBlue,
            citecolor=MidnightBlue,
            urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\EOL}{\mbox{\textup{\textsc{End-of-Line}}}}
\newcommand{\PPAD}{\ensuremath{\mathsf{PPAD}}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}          
\newcommand{\QQ}[1]{\mathbb{Q}_{#1}}  

\newcommand{\F}{\mathcal{F}}
\DeclareMathOperator{\bits}{bits}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\Nm}[1]{\mathrm{N}_{#1}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\Rset}[2]{\mathcal{R}(#1,#2)}

\newcommand{\cent}[1]{\langle #1\rangle_N}

\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\range}[1]{[#1]}

\hypersetup{
  pdftitle={A deterministic reduction of integer factoring to End-of-Line},
  pdfauthor={},
}
\title{Integer Factorization Reduces to Finding Nash Equilibrium}

\author{Manolis Zampetakis \\[2pt] \normalsize Yale University \\ \normalsize \texttt{manolis.zampetakis@yale.edu}}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We give a polynomial-time reduction that shows the inclusion of integer factorization to PPAD. The main construction is randomized but can be derandomized using the recent AI-led developments in analytic number theory. The approach and construction is very different from the existing approaches to show cryptographic hardness of computing Nash equilibria and in particular does not imply the hardness of the complexity class CLS.
\end{abstract}

\vspace{30pt}

\paragraph{AI Usage.} The main result of this paper was obtained via long conversations with multiple AI systems and human experts over the last couple of years. The high-level approach was conceived two years ago but the crucial steps towards its realization were made after the release of GPT Astra 6.2. The proof was completed on December 17th, 2026 after the release of GPT Astra 6.3. 

\paragraph{Plan going forward.} The human author has understood, verified, and simplified the proof significantly and expects to upload a much more approachable version of the proof within the next couple of weeks. During the discussions that led to obtaining this result some other interesting results have been obtained about PPAD and about the TFNP complexity of problems in the generic ring model. Human readable versions of these results are also under preparation with co-authors and will be uploaded within the next month.

\paragraph{Acknowledgements.} Obtaining this results was the outcome of long discussions not only with AI but also with the human experts: Constantinos Daskalakis, Katerina Sotiraki, and Ilias Zadik.

\clearpage

\section{The result and the reduction}
\label{sec:result}

Write $\F(m)$ for the sorted list of prime factors of $m$, with multiplicity, including the empty list for $m=1$. We use binary encodings of positive integers. For proper-divisor finding the required output is a divisor $1<d<m$ on composite inputs, with primality or $m=1$ reported directly in the remaining cases.

\begin{theorem}
\label{thm:deterministic}
Using the zero-free theorem of Cureton and Thorner \cite[Cor.~1.2,
$K=\Q$]{CT26}, complete factorization and proper-divisor finding belong
to \PPAD{} under deterministic polynomial-time many-one reductions.  In
fact the graph for complete factorization can be made to have just two
endpoints, one given source and one sink carrying $\F(N)$.
\end{theorem}

\begin{theorem}
\label{thm:randomized}
Independently of the zero-free theorem, both problems have randomized
polynomial-time many-one reductions to \EOL.  For any $s\ge 1$ the graph
is always legal, and with probability at least $1-2^{-s}$ every answer
decodes correctly.  The running time is polynomial in $\bits(N)+s$.
\end{theorem}

Je\v{r}\'abek~\cite{Jer16} asked whether the parity reduction for
factoring could be made directed.  We use the indexed-source and
modular-cancellation viewpoint of the supplied manuscripts~\cite{Supplied26}.
The key is to produce two families of indexed sources for the \emph{same}
factoring problem and exploit an explicit integer identity between their
sizes.

\paragraph{Graph convention.}
A graph has binary vertex labels of polynomial length and two local
algorithms for predecessor and successor.  Arcs between distinct vertices
are reciprocal.  Each vertex has at most one incoming and one outgoing
arc.  An endpoint has exactly one incident arc, with a single incoming arc
at a sink and a single outgoing arc at a source.  Isolated vertices are
allowed.  A missing pointer is encoded by the vertex itself.  Invalid
labels are isolated and all encodings have unique padding.  The designated
source is placed at the all-zero string by an explicit transposition.  An
answer is any other endpoint.  These conventions give the usual circuit
formulation~\cite{Pap94}.  A fixed polynomial-time algorithm on a label
and the input compiles uniformly into polynomial-size circuits.

\paragraph{Joining endpoints.}
We always join an exposed sink to an exposed source by a new directed
edge.  Reversing a graph exchanges their roles.  For an indexed list of
endpoints, each endpoint has a computable index and the label is
computable from the index.  Copies are specified by tags.  We can thus
join equally long lists in either order of computation, even when their
length is exponential.  For a family of $k$ designated sources, the term
\emph{other endpoint} excludes all $k$ of them.

\paragraph{Overview.}
Sections~\ref{sec:parameters}--\ref{sec:projective} construct one graph
for a pair of quadratic parameters, temporarily assuming an algorithm for
norm equations.  The quadric supplies $N$ indexed sources.  The projective
construction uses copies of this graph to cancel multiples of $N$ at
individual vertices.  Its remaining signed excess is $(N-1)^2$, which
leaves one source after canceling $N(N-2)$.  Section~\ref{sec:norms}
constructs the norm algorithm using smaller factorizations.
Section~\ref{sec:elimination} removes all oracle calls.
Section~\ref{sec:randomized} supplies a nonrecursive randomized
alternative.

\section{Quadratic parameters and local failures}
\label{sec:parameters}

We may handle primes, even inputs and perfect powers directly when looking
for a proper divisor.  The remaining $N$ is odd and has at least two
distinct prime divisors.  Put $R=\Z/N\Z$.  Call a pair of units $a,b$
\emph{good} if for two distinct primes $P,Q\mid N$ the matrix
\[
  \begin{pmatrix} [a]_P & [b]_P \\ [a]_Q & [b]_Q \end{pmatrix}
  \quad\text{is invertible over } \FF_2,
  \qquad
  [c]_P = \frac{1-(c/P)}{2}.
\]
We refer to a choice of $(a,b)$ as a row.  We need no test for goodness.
For a good pair none of $a,b,ab,b/a$ is a square in $R$, since each fails
at one of the two primes.

Throughout, $R[\sqrt{h}]$ means the free quadratic algebra
$R[T]/(T^2-h)$, including when $h$ is a square.  A scalar audit
distinguishes zero, a unit, and a nonzero nonunit.  In the last case
taking a gcd gives a proper divisor.  In particular we never assume that
$R$ is reduced.

\begin{lemma}
\label{lem:biquadratic}
On a good row every nonzero nonunit in
\[
  B = R[u,v]/(u^2-a,\,v^2-b)
\]
yields a proper divisor in polynomial time.
\end{lemma}

\begin{proof}
In $A=R[u]$, test $x+yu$ by its norm $x^2-ay^2$.  If the norm is a nonzero
nonunit we are done.  If it is zero, audit $x,y$.  A unit $y$ gives a
square root of $a$, and $y=0$ forces $x$ to be zero or a nonunit.  This
proves the assertion in $A$.  The same reasoning applies to any quadratic
parameter known to have no square root in $R$.

For $z=z_0+vz_1$ audit the coefficients in $A$.  If just one coefficient
is nonzero and a unit, then $z$ is a unit.  With both units, a nonzero
nonunit $z_0^2-bz_1^2$ gives the preceding case.  If this relative norm
vanishes, write $z_0/z_1=x+yu$.  Then $x^2+ay^2=b$ and $2xy=0$.  After
scalar audits one of $x,y$ is zero, so either $b$ or $b/a$ is a square,
impossible.  The norm tests are exact since an element times its conjugate
is its norm, and conjugation preserves units.
\end{proof}

For a unit $c$ write $\Nm{c}(X,Y)=X^2-cY^2$.  We will use the following
interface for $c=a,b$ and for the square class of $b/a$.
\begin{quote}
  Given $t\in R^\times$, return a proper divisor or a specified pair
  $(X,Y)$ with $\Nm{c}(X,Y)=t$.  The same input must give the same output
  on every evaluation.
\end{quote}
For $b/a$ we can use $ab$ instead by replacing $Y$ with $aY$ in the
output.  All interfaces are deterministic once a random tape, if used, has
been fixed.

\begin{lemma}
\label{lem:conic-chart}
Suppose $c$ is nonsquare in $R$.  For $t=0$ use one label, and for a unit
$t$ use $N+1$ labels.  There are reciprocal partial maps between these
labels and solutions of $\Nm{c}(X,Y)=t$.  With the interface above, any
failure from either side produces a proper divisor.
\end{lemma}

\begin{proof}
At zero use $(0,0)$.  Any other solution yields a divisor by the quadratic
argument of Lemma~\ref{lem:biquadratic}.  For a unit $t$, divide the
solution in $R[\theta]$, $\theta^2=c$, by the specified norm-$t$ element.
It remains to encode norm one.  Use
\[
  s \longmapsto \frac{1+s\theta}{1-s\theta} \quad (s\in R),
  \qquad
  \infty \longmapsto -1 .
\]
A zero denominator norm would give a square root of $c$, and a nonzero
nonunit gives a divisor.  For a point $U+V\theta$ the inverse is $V/(U+1)$
when $U+1$ is a unit, by $U^2-cV^2=1$.  If $U+1=0$, then $V^2=0$.  Use
$\infty$ only for $V=0$, and otherwise take $\gcd(V,N)$.  For finite $s$,
the computed $U+1=2/(1-cs^2)$ is a unit.  These identities give both round
trips, including over prime powers.
\end{proof}

\section{An indexed family of exactly \texorpdfstring{$N$}{N} sources}
\label{sec:sources}

Consider the affine quadric
\begin{equation}
\label{eq:quadric}
  x^2-ay^2-z^2+bw^2 = 1 .
\end{equation}
We give two finite sets of labels, ranked by mixed radix within the cases
below.  The counts are of \emph{ambient labels}, with no test for being a
unit built into the rank.

\paragraph{Norm coordinates $\cL$.}
Take $t=x^2-ay^2$.  Use the charts of Lemma~\ref{lem:conic-chart} for the
values $t$ and $t-1$ of $\Nm{a}$ and $\Nm{b}$.  At $t=0,1$ one of the
charts has a single label.  Give every other $t$ the two full charts.  A
nonzero nonunit among $t,t-1$ immediately factors $N$.  The size is
\begin{equation}
\label{eq:L}
  L = (N-2)(N+1)^2 + 2(N+1) = N^3-N .
\end{equation}

\paragraph{Hyperbolic coordinates $\cH$.}
Put $U=x-z$, $V=x+z$.  Then $UV=1+ay^2-bw^2$.  Take $y,w\in R$ and any
nonzero $U$, auditing it before division to recover $V$.  At $U=0$ take
arbitrary $V$ and use the chart for
\[
  y^2-(b/a)w^2 = -1/a .
\]
Recover $x,z$ by dividing $V+U,V-U$ by two.  Conversely the point
determines the case and the parameters.  The size is
\begin{equation}
\label{eq:H}
  H = N^2(N-1) + N(N+1) = N^3+N .
\end{equation}

Decode in one chart and encode in the other.  Keep a pair only when both
computations succeed and are reciprocal.  These tests are local.  On a
good row, with a working norm interface, every unmatched label on either
side gives a factor.  Indeed the chart algorithms either give a divisor or
have the stated round trips.  If the reverse test encounters a divisor it
is available to the forward test as well.  We do not assume either chart
is a total parametrization over a composite ring.

\begin{lemma}
\label{lem:N-sources}
There is a graph with $N$ specified indexed sources in which, on a good
row with a working interface, every other endpoint gives a proper divisor.
\end{lemma}

\begin{proof}
For a set $S$ write $\binom{S}{2}$ for its unordered pairs of distinct
elements.  Use the reciprocal partial matching just constructed on the
first summands of
\[
  \cD = \bigl(\range{N^3}\times\cH\bigr)\ \sqcup\ \binom{\cL}{2},
  \qquad
  \cE = \bigl(\range{N^3}\times\cL\bigr)\ \sqcup\ \binom{\cH}{2},
\]
and its induced matching in the reverse direction on pairs.  Here
$\range{k}=\{0,\dots,k-1\}$.  A failed pair supplies a failed member.  The
signed count is
\[
  |\cD|-|\cE| = N^3(2N) - \frac{(H-L)(H+L-1)}{2} = N .
\]
Ranking pairs uses the two sorted ranks and triangular numbers.
Unranking uses binary search.

Orient the partial matching from $\cD$ to $\cE$.  Give every element of
$\cE$ an arc to the element of $\cD$ of the same rank.  Give each of the
last $N$ ranks of $\cD$ its own fresh predecessor, the corresponding
indexed source.  All unmatched labels are now proper endpoints, and all
matched labels are internal.
\end{proof}

\section{A projective identity and its directed realization}
\label{sec:projective}

Let $\cP$ consist of triples in $R^3$ whose first nonzero coordinate is
$1$, of size $N^2+N+1$.  We use this literal chart even over a ring.
Write
\[
  e_1=1,\quad e_2=u,\quad e_3=v,
  \qquad L_i = x_i e_i,
  \qquad L_* = L_1+L_2+L_3 .
\]
A label $P=(x_1,x_2,x_3)$ is regular if each nonzero coordinate is a unit
and $L_*$ is a unit in $B$.  Since $L_*\ne 0$, a nonregular label gives a
divisor on a good row.  Let $\pi\colon B\to R$ be projection onto the
coefficient of $1$ in the basis $1,u,v,uv$.  On regular labels set
\[
  w_i(P) = \pi(L_i/L_*),
  \qquad
  s_i(P) = \cent{2w_i(P)-1},
\]
where the brackets take the unique integer representative in
$[-(N-1)/2,(N-1)/2]$.  Linearity gives
\begin{equation}
\label{eq:charge}
  \sum_i w_i(P) = 1,
  \qquad
  1+\sum_i s_i(P) = k(P)N,
  \qquad
  k(P)\in\{-1,0,1\}.
\end{equation}
At $x_i=0$ the weight $s_i$ is $-1$.  At the $i$th coordinate point it is
$+1$.

\begin{lemma}
\label{lem:involution}
For each $i$, among the regular labels with $x_i\ne 0$ and at least one
other nonzero coordinate there is a partial involution that negates $s_i$.
At a regular label any failure gives a divisor on a good row.
\end{lemma}

\begin{proof}
Divide by $x_i$ to put that coordinate equal to $1$.  For the other
indices $j,k$, write
\[
  t = \alpha e_j/e_i + \beta e_k/e_i,
  \qquad
  h = \alpha^2 e_j^2/e_i^2 - \beta^2 e_k^2/e_i^2 \in R .
\]
The two basis ratios are independent over $R$, so both the sum and the
difference of the two terms are nonzero.  Their product is $h$.  If $h$ is
a nonzero nonunit we obtain a divisor.  If $h=0$ the sum is a nonzero
nonunit, covered by Lemma~\ref{lem:biquadratic}.  Otherwise replace
$(\alpha,\beta)$ by $(\alpha/h,-\beta/h)$, sending $t$ to $t^{-1}$.
Restore the first nonzero coordinate to $1$.  The support is unchanged,
$1+t^{-1}=(1+t)/t$ is a unit, and the transformation is involutive.
Moreover
\[
  \frac{1}{1+t^{-1}} = 1-\frac{1}{1+t} .
\]
Thus $w_i$ goes to $1-w_i$.  Centered lifting negates $s_i$ exactly.  A
fixed label has zero weight and needs no edge.
\end{proof}

\begin{proposition}
\label{prop:one-source}
With the norm interface there is a single-source \EOL{} instance for one
row.  On a good row every answer yields a proper divisor.  On other rows
the graph is legal and an answer may instead report failure.
\end{proposition}

\begin{proof}
We describe each unit of an integer multiplicity as a separate vertex,
called a port.  A positive port has its incoming edge supplied externally
and its outgoing edge supplied locally.  A negative port has the opposite
convention.

At each regular $P$ install a positive port of weight $1$ and $|s_i(P)|$
ports of sign $\sgn(s_i(P))$ for each $i$.  At a nonregular label install
only the positive port of weight $1$ and the prescribed
coordinate-boundary ports ($-1$ for a zero coordinate, $+1$ for a
coordinate point in its own direction).  They need no local edges, since
this label gives a divisor on a good row.

\emph{Local edges.}
At a regular label match positive to negative ports in fixed order,
directing the edges from positive to negative.  By~\eqref{eq:charge} the
remainder is empty or consists of exactly $N$ ports of one sign.  For a
positive remainder, send each port to the corresponding source of a fresh
copy of Lemma~\ref{lem:N-sources}.  For a negative remainder, reverse that
copy and send its indexed sinks to the negative ports.  Index the copy by
$P$ and enable it only when required.

\emph{External edges.}
For every nonboundary $i$ match the ports by Lemma~\ref{lem:involution},
preserving their index in the absolute multiplicity and directing from
negative to positive.  A failed test leaves the corresponding edge absent.
For the remaining ports use separate, fresh boundary vertices.  Give each
positive port an incoming edge from its boundary vertex and each negative
port an outgoing edge to its boundary vertex.  These edges include the
weight-$1$ port at every label and all the coordinate-boundary ports.
They make their boundary vertices proper endpoints even at nonregular
labels.

\emph{Boundary count.}
Each of the three zero-coordinate lines has $N+1$ labels, with separate
ports at intersections.  The three coordinate points each supply one
additional positive port.  The fresh sources minus the fresh sinks
therefore number
\[
  (N^2+N+1) + 3 - 3(N+1) = (N-1)^2 .
\]
These two lists are explicitly indexed by the full chart, the three
points, and three copies of the two-coordinate chart.  Join all the sinks
to the first equally many sources.  Use $N-2$ additional reversed copies
of Lemma~\ref{lem:N-sources} to absorb $N(N-2)$ of the remaining sources.
The number of surviving specified sources is exactly
\[
  (N-1)^2 - N(N-2) = 1 .
\]

All matchings use a constant number of integer intervals per label.  A
port needs only its type, its index within an interval, and the
underlying label.  No sum over the projective plane is evaluated by a
circuit.  Any other endpoint is either inherited from a copy of
Lemma~\ref{lem:N-sources}, at a nonregular label, or at a failure of the
inversion test.  Each case gives a divisor on a good row.

For arbitrary rows use unit tests before every division, verify outputs,
and keep partial matches only on mutual agreement.  An impossible case on
a good row can be treated as a failed local test.  The
identity~\eqref{eq:charge} holds on every regular label regardless of the
row.  The indexed boundary edges and the specified source are
unconditional.  Thus unsuccessful parameter choices cannot invalidate the
graph.
\end{proof}

\section{Deterministic construction of all norm representatives}
\label{sec:norms}

Write $n=\bits(N)=\floor{\log_2 N}+1$.  We answer each norm query using
polynomially many calls to $\F$ on inputs of bit length at most $3n/4$.
Section~\ref{sec:elimination} explains why this suffices.

The obstacle is that a modular norm equation can have a local obstruction
when lifted to $\Q$.  We first lift the target to a rational number with
short numerator and denominator.  We then correct its local obstructions
in pairs.  For each correction we construct an auxiliary $d$ with a known
square root modulo $N$.  A rational norm for $Ad$ becomes a modular norm
for $A$, so we can undo every correction after reducing modulo $N$.  The
key size bound is on the unfactored part of $d$, obtained by placing a
square just above a multiple of $N$.

\subsection{Small primes with a prescribed character pattern}
\label{sec:small-primes}

\begin{lemma}
\label{lem:small-primes}
Fix a constant $j$.  Let $\chi_1,\dots,\chi_j$ be quadratic characters,
possibly principal, viewed on the units modulo $m$.  Any sign pattern in
the image of this group occurs at an odd prime $r\nmid mD$ of size
polynomial in $\log(2mD)$, where $D\ge 1$ is an arbitrary exclusion
integer.  Under \cite[Cor.~1.2]{CT26} one may use $C_j(\log(2mD))^{128}$
with an effective constant.

In particular, in $V=(\Z/m\Z)^\times/((\Z/m\Z)^\times)^2$, the classes of
such small primes with $\chi_1=\dots=\chi_j=1$ span the intersection of
the $j$ kernels, using the bound for $j+1$.
\end{lemma}

\begin{proof}
Pass to modulus $M=2mD$.  The map on unit groups to the old modulus is
surjective.  For any product character $\chi$ modulo $M$, write $\delta=1$
for the principal character and $0$ otherwise.  By the fixed zero-free
half-plane, with $\sigma=63/64$,
\begin{equation}
\label{eq:explicit}
  \sum_{l\le X}(1-l/X)\chi(l)\Lambda(l)
  = \delta X/2 + O\bigl(X^{\sigma}\log(2M)\bigr).
\end{equation}
Here $\Lambda$ is the von Mangoldt function.  We include the uniformity
argument.  Set $G(s)=(s-1)^{\delta}L(s,\chi)$.  This function is
holomorphic and nonvanishing on the disk of center $2+it$ and radius
$1+3/128$, whose left edge is strictly to the right of $31/32$.  Missing
Euler factors are nonzero there.  Subtracting the mean from the periodic
sequence $\chi(l)$ leaves partial sums bounded by $2M$.  Partial summation
and the corresponding integral for the mean term give
$|G(s)|\ll M(2+|t|)^2$ on the disk.  At the center the Euler product
bounds the modulus below by a positive constant.  Apply
Borel--Carath\'eodory to the analytic logarithm with its center value
subtracted, then Cauchy's estimate on an intermediate disk.  This bounds
$G'/G$ by $O(\log(2M(2+|t|)))$ up to radius $1+2/128$.  Moving the line
of integration of
\[
  \frac{1}{2\pi i}\int_{(2)} -\frac{L'}{L}(s,\chi)\,\frac{X^s}{s(s+1)}\,ds
\]
to $\sigma$ gives~\eqref{eq:explicit} from the pole at $1$ when present.
The kernel has inverse Mellin transform $(1-u)_+$, and its quadratic decay
makes the shifted error integral absolutely convergent.

The pattern indicator on units is a product of $j$ factors
$(1\pm\chi_i)/2$.  Its principal coefficient after collecting characters
is at least $2^{-j}$ by consistency.  Apply~\eqref{eq:explicit} and remove
prime powers of exponent at least two at cost $O(\sqrt{X}\log^2(2X))$.
The claimed bound makes the remaining sum positive.  For the span
assertion a separating functional on $V$ would supply one additional
character with a consistent pattern missed by every listed prime, a
contradiction.
\end{proof}

At a known odd prime the lemma finds a nonresidue for Tonelli--Shanks,
giving deterministic polynomial-time square roots there.

\subsection{Rational norm equations with factored coefficients}
\label{sec:rational-conics}

For $H,C\in\Q^\times$ write $(H,C)_v$ for the Hilbert symbol at a place
$v$ of $\Q$.  We use its symmetry, bimultiplicativity and product
formula, and the local-global theorem for ternary quadratic
forms~\cite{Ser73}.  In particular $(H,C)_v=1$ means that $X^2-HY^2-CZ^2$
is isotropic over $\QQ{v}$.  At odd primes we use
\begin{equation}
\label{eq:hilbert}
  (p^i u, p^j w)_p
  = \leg{-1}{p}^{ij}\leg{u}{p}^{j}\leg{w}{p}^{i}
  \qquad (u,w \text{ units at } p).
\end{equation}

\begin{lemma}
\label{lem:rational-conic}
Given nonzero factored integers $H,C$ with $(H,C)_v=1$ everywhere, one
can find a primitive integral solution to
\[
  X^2-HY^2 = CZ^2
\]
in deterministic polynomial time given deterministic square roots at the
known coefficient primes.  Without that subroutine one can use randomized
square roots at these primes.
\end{lemma}

\begin{proof}
We give details of the lattice method for rational conics~\cite{CR03}.
Remove square factors by variable scalings.  If a prime divides two
squarefree coefficients, multiply the equation by that prime and remove
squares again, transferring the prime to the third coefficient.  Here the
first coefficient initially equals $1$.  Keep the invertible rational
changes of variables.  The form is indefinite and rationally isotropic.
We obtain $\sum_{i=1}^3 b_i x_i^2=0$ with pairwise coprime squarefree
signed coefficients.  Put $D=|b_1b_2b_3|$.

For each prime $l\mid b_i$, impose one linear relation modulo $l$ between
the other two coordinates to make their two terms sum to zero modulo $l$.
Indeed a primitive local zero cannot have both those coordinates divisible
by $l$, by the valuation one of $b_i$.  Thus the required ratio exists,
and is obtained by a prime-field square root, or by equality of parities
at $2$.  The lattice of all these relations has index $D$.  For odd $D$
add the condition $\sum x_i=0 \bmod 2$.  If $b_i$ is even, the other
coordinates $x_j,x_k$ already have equal parity, and imposing
\[
  (b_i/2)x_i + ((b_j+b_k)/2)x_j = 0 \bmod 2
\]
forces divisibility of the form by four.  The resulting lattice has index
at most $2D$ and the form takes values in $2D\Z$.

In coordinates scaled by $\sqrt{|b_i|}$ the covolume is at most
$2D^{3/2}$.  The open cylinder where the sum of the squares on each sign
side is less than $2D$ has volume $4\sqrt{2}\pi D^{3/2}>16D^{3/2}$.
Minkowski's theorem gives a nonzero lattice vector in it.  Its signed
value is strictly between $-2D$ and $2D$, hence zero.

For an explicit search, compute a lattice basis by integer normal form and
LLL-reduce for the positive norm $\sum|b_i|x_i^2$, using exact rational
Gram computations~\cite{LLL82}.  If the first squared length is below
$2D$ we are done.  Otherwise the squared Gram--Schmidt lengths are at
least $2D,D,D/2$ in order, by the LLL inequalities with parameter $3/4$.
Enumerate squared lengths below $4D$ in reverse Gram--Schmidt order.  Each
successive coefficient lies in an interval of bounded length given the
later coefficients, so only a constant number of vectors are tried.  One
lies in the cylinder.  Undo the scalings and clear denominators and common
factors.  Bit lengths stay polynomial.
\end{proof}

\subsection{Solving a modular norm equation by decreasing the bit length}
\label{sec:modular-norm}

\begin{lemma}
\label{lem:modular-norm}
Fix $C_0$.  For sufficiently large odd $N$ let $1<A\le n^{C_0}$ be
squarefree, coprime to $N$, and $1 \bmod 8$.  Given a unit $t$ modulo $N$,
we can deterministically find either a proper divisor of $N$ or a solution
to
\[
  X^2-AY^2 = t \bmod N
\]
in polynomial time with oracle calls to $\F$ only on integers of bit
length at most $3n/4$.
\end{lemma}

\begin{proof}
For nonzero integers $H,C$ denote the set of places with $(H,C)_v=-1$ by
$\Rset{H}{C}$.  The method constructs auxiliary integers that are squares
with known roots modulo $N$, but have specified nonsquare classes at
primes of $\Rset{A}{C}$.

\paragraph{Short numerator and denominator.}
Find $u,v$ with $0<|u|,|v|\le\sqrt{N}$ and $u\equiv vt \bmod N$.  Run
extended Euclid on $N$ and the least positive representative of $t$,
stopping at the first remainder $u\le\sqrt{N}$.  Its coefficient $v$ of
$t$ has the required size since the preceding remainder $u'$ and
coefficient $v'$ satisfy $u'|v|+u|v'|=N$ and $u'>\sqrt{N}$.  A nonunit $u$
or $v$ gives a proper divisor.  Factor $|u|,|v|$ by shorter queries, and
put $T=uv$.  It suffices to represent $T$ and divide the resulting
coordinates by $v$.

Compute $S=\Rset{A}{T}$ using~\eqref{eq:hilbert}.  This is an even set of
odd primes dividing $AT$, by the product formula, positivity of $A$ and
the fact that $A$ is a square over $\QQ{2}$.  All these primes are coprime
to $N$ and at most $\sqrt{N}$ for sufficiently large $N$.  Factor $A$ by
trial division.  If $S$ is nonempty select a common small odd prime
$q\nmid NAT$ with $(A/q)=-1$ by Lemma~\ref{lem:small-primes}.  The
associated quadratic character is nontrivial since $A>1$ is squarefree.

For each $p\in S$ we will construct a positive, fully factored integer
$c_p$ prime to $N$ satisfying
\begin{equation}
\label{eq:cp}
  \Rset{A}{c_p} = \{p,q\},
  \qquad
  c_p = \Nm{A}(X_p,Y_p) \bmod N
\end{equation}
with explicit coordinates.  We stop at any proper divisor found along the
way.

\paragraph{An auxiliary integer for $p$.}
Choose $k=1$ if $(N/p)=1$, and otherwise a small prime $k\nmid 2Npq$ with
$(k/p)=-1$.  Compute a nonzero root of $kN$ modulo $p$.  Choose a residue
$x_q$ with $((x_q^2-kN)/q)=-1$ by trying the $q$ residues.  Such a residue
exists since $\sum_{j \bmod q}((j^2-kN)/q)=-1$ by counting
$(j-y)(j+y)=kN$ over $\FF_q$.

Use CRT to take the first integer $x>\sqrt{kN}$ in the chosen root class
modulo $p$ and the class $x_q$ modulo $q$.  If $p^2\mid x^2-kN$, add $pq$
to $x$.  The derivative $2x$ is a unit modulo $p$, so the new lift is not
a root modulo $p^2$.  Put
\[
  d = x^2-kN = pD,
  \qquad
  0<D\le 4q\sqrt{kN}+4pq^2 .
\]
We have $v_p(d)=1$ and $(d/q)=-1$.  Since $k,q$ are polynomial in $n$ and
$p\le\sqrt{N}$, we have $D\le n^{O(1)}\sqrt{N}$, hence $\bits(D)\le 3n/4$
for all sufficiently large $N$.  Ask for $\F(D)$ to obtain the full
factorization of $d$.  Also $0<x<N$ for such $N$.  A failed unit test on
$x$ gives a proper divisor.  Otherwise $d$ is a unit with known square
root $x$ modulo $N$.

\paragraph{Prescribing two simultaneous pairs of negative symbols.}
Fix this $d$.  We construct $c=c_p$ with
\begin{equation}
\label{eq:two-pairs}
  \Rset{A}{c} = \Rset{d}{c} = \{p,q\}.
\end{equation}
At $q$ both first arguments are nonsquare units, so $v_q(c)=1$ suffices.
At $p$ the prescription depends on whether $p\mid A$.
\begin{itemize}
\item If $p\mid A$, both valuations $v_p(A),v_p(d)$ equal one.  Require
  $c$ to be a nonsquare unit at $p$.
\item If $p\nmid A$, then $(A/p)=-1$ since $p\in S$.  Take $c=pw$ at $p$
  with $w$ a unit and $(-Dw/p)=-1$.  Formula~\eqref{eq:hilbert} gives both
  negative signs.
\end{itemize}
At every other odd prime dividing $Ad$ require $c$ to be a square unit.
Require $c\equiv 1 \bmod 8$ and $c>0$.

Set $c_0=q$ in the first case and $c_0=pq$ in the second, and put
\[
  m = 8\prod_{\substack{l\mid Ad\\ l \text{ odd prime}}} l,
  \qquad
  V = (\Z/m\Z)^\times/((\Z/m\Z)^\times)^2 .
\]
The requirements at primes of $m$ specify the unit square classes of the
multiplier $c/c_0$, hence a vector $\eta\in V$.  This includes removing
the prescribed valuation of $c_0$ at $p$ before taking the unit class.
Coordinates of $V$ are the odd-prime Legendre bits and the two bits of a
unit modulo $8$.

For $H=A,d$ the character
\[
  \theta_H(z) = \prod_{l\mid m,\ l \text{ prime}} (H,z)_l
\]
is well defined on $V$, using unit lifts at the primes of $m$.  At odd
primes the unit classes are determined by the Legendre symbol and at $2$
by reduction modulo $8$.  For a positive prime $r\nmid m$, the product
formula gives $\theta_H(r)=(H/r)$.  Moreover $\theta_H(\eta)=1$.  Indeed
the required local symbols for $c_0\eta$ at primes of $m$, together with
those for $c_0$ elsewhere, are negative exactly at $p,q$.  Their product
is $1$, as is the product for $c_0$ alone.

By Lemma~\ref{lem:small-primes}, small primes $r\nmid 2NAdq$ with
$(A/r)=(d/r)=1$ span $\ker\theta_A\cap\ker\theta_d$.  Find a subset whose
product has class $\eta$ by binary linear algebra.  Set $c=c_0\prod r$
over this subset.  The added primes contribute only positive symbols,
proving~\eqref{eq:two-pairs}.  No factor of $N$ is used in the linear
algebra.  In particular the method requires no prime in an individually
specified large arithmetic progression.

\paragraph{Returning to the modular norm.}
By~\eqref{eq:two-pairs}, $\Rset{Ad}{c}$ is empty.
Lemma~\ref{lem:rational-conic} now applies with known factorizations.  In
general, convert a primitive solution of $X^2-HY^2=CZ^2$ for units
$H,C \bmod N$ to an affine solution modulo $N$ as follows.  If $Z$ is a
unit divide by it.  A nonzero nonunit gives a divisor.  If $Z=0 \bmod N$
then $Y$ is a unit, since a prime dividing both $N$ and $Y$ would divide
$X,Y,Z$.  Thus $h=X/Y$ is a square root of $H$ in $R$ and
\[
  \left(\frac{C+1}{2},\ \frac{1-C}{2h}\right)
\]
has norm $C$.  For $H=Ad$, multiply the second affine coordinate by $x$,
the known square root of $d$ modulo $N$.  This proves~\eqref{eq:cp}.

Finally $\Rset{A}{T\prod_{p\in S}c_p}$ is empty since the occurrences of
$q$ cancel by parity and each $p\in S$ is corrected once.  Apply
Lemma~\ref{lem:rational-conic} and the same affine conversion, including
when $S$ is empty.  In $R[\sqrt{A}]$ divide the resulting element by the
product of the elements in~\eqref{eq:cp}, then by $v$.  The norms of the
divisors are units.  The output has norm $T/v^2=t$.

There were at most $2+|S|$ shorter queries.  All remaining factorizations
are assembled from the known lists and small primes.  All products have
polynomial bit length, as $|S|=O(n)$ and each linear system uses a modulus
of polynomial bit length and only polynomially many small primes.  We fix
all choices, including signs of roots and linear-system solutions, by
deterministic algorithms.  The construction therefore works uniformly for
every label of the graph.
\end{proof}

\section{Eliminating all factorization queries}
\label{sec:elimination}

\subsection{A reduction relative to shorter inputs}
\label{sec:relative}

For any two distinct odd prime divisors $P,Q$ of the current modulus $N$,
there exist distinct small primes $a,b$, both $1 \bmod 8$ and not
dividing $N$, with
\[
  ((a/P),(a/Q)) = (-1,+1),
  \qquad
  ((b/P),(b/Q)) = (+1,-1).
\]
Indeed these patterns, together with the two bits specifying $1 \bmod 8$,
are consistent by CRT.  Apply Lemma~\ref{lem:small-primes} with exclusion
of the primes dividing $N$.  Thus the list of \emph{all} ordered distinct
pairs of such primes up to a fixed polynomial in $n$ contains a good row.
The list is generated without $P,Q$.  Lemma~\ref{lem:modular-norm}
applies to each of $a,b,ab$, increasing its constant $C_0$ if necessary.
Use direct trial division for the bounded initial input lengths in these
arguments.

We recall explicitly how to compile successive graph requests.  Suppose a
deterministic controller asks for an answer to each of a polynomially
bounded sequence of legal one-source graphs, with later requests
determined by previous answers.  Each copy carries its preceding answer
history.  At every nondesignated endpoint that needs another query attach
a fresh copy of that query graph, identified by the extended history.  Use
its specified source to join to a sink.  To join to a source reverse the
new copy and use its specified sink.  Perform the same operation in the
resulting orientation at later steps.  A one-edge graph can encode an
immediate return.  Invalid histories are isolated, using replay of the
controller and direct checks of each endpoint in the corresponding
original query graph.  An edge between copies is available in both
directions by appending or deleting the last answer.  Only the initial
source and terminal answers remain.  A label needs a history and one
active query vertex.  This construction works relative to any fixed
function oracle.

Use this controller to try the parameter list until a reported divisor
passes the elementary divisor test.  On a good row all answers work, so
any sequence of answers succeeds.  To produce $\F(N)$, split a current
composite by the same procedure until only primes remain, processing
factors in a fixed order.  Elementary splits require no graph.  At most
$n$ splits occur.  All the individual row queries can be handled by one
controller with a polynomial bound in $n$.  For a current cofactor
$M\le N$ the shorter queries in Lemma~\ref{lem:modular-norm} have length
at most $3\bits(M)/4\le 3n/4$.  Thus we have obtained an ordinary
polynomial-size \EOL{} reduction for $\F(N)$ \emph{relative} to the
function $\F$ on inputs of length at most $3n/4$.  Relative running time
includes reading and writing query answers.  It remains to implement this
recursion within a single pair of polynomial-size circuits.

\subsection{A substitution lemma for uniquely verifiable functions}
\label{sec:substitution}

\begin{lemma}
\label{lem:substitution}
Let $f$ be a total function with polynomially bounded, uniquely encoded,
polynomial-time verifiable outputs.  Suppose there is a uniform
polynomial-time reduction to one-source \EOL{} for $f(x)$ relative to $f$
on inputs of length at most $\rho|x|$, for a fixed $\rho<1$.  Assume the
bounded initial lengths are directly solvable.  Then $f$ has a uniform
polynomial-time reduction to \EOL{} with exactly one source and one sink.
The source has a fixed label, and the sink has a canonical label
determined by $x,f(x)$.
\end{lemma}

\begin{proof}
Literal recursive substitution could require a separate circuit for each
oracle gate at every level.  Instead, we arrange for a completed query to
be represented solely by its verified answer.  One unfinished computation
at a time is encoded in a vertex.

\paragraph{Step 1. Normalize the relative graph.}
Let $G$ be the relative graph with designated source $s$.  Keep $G$ and
introduce, for every verified value $y=f(x)$, a reversed copy $G_y$.  The
latter consists of labels carrying $y$, with verification required for
validity.  There is exactly one such copy.  Join each endpoint $v\ne s$ of
$G$ to its counterpart in the reversed copy, with the unique orientation
that fills both missing edges.  On the forward side $y$ is computed by the
relative decoder at $v$.  On the reverse side drop the tag and the
verified output.  All these joins are reciprocal since the output is
unique.  Only $s$ and $(s,y)$ remain as endpoints.  Give these two
endpoints fresh outer terminals with fixed tags, carrying $y$ at the sink.
We can insert a second dummy vertex on each terminal edge so the immediate
neighbors of the outer terminals have known labels.  In particular the
local algorithm at the outer terminals needs no oracle calls.  This whole
step is still relative to the smaller oracle.

\paragraph{Step 2. Replace a single oracle computation by a graph.}
Inductively, for each allowed query $z$ we have an ordinary graph with
just its specified source and a canonical sink labeled by $f(z)$.  For a
deterministic polynomial-time oracle computation on fixed data $b$,
implement the transition from its start to its complete answer transcript
as follows.  At each verified prefix run the ordinary deterministic
computation up to its next query or termination.  In the query case
insert a copy of the inductive graph for $z$, tagged by $b$ and the
prefix.  Link the prefix to the child source, and its sink to the prefix
extended by the answer on that sink.  At termination expose an end vertex
carrying the complete transcript.  Include an entry and exit also for
zero-query computations.

A prefix is checked by replay using the purported answers and the
verifier of $f$.  This requires no oracle.  Only actual prefixes pass, and
every prefix has a unique next query or a unique termination.  At a
nonempty prefix the preceding child sink label can be reconstructed from
the last query and its verified answer.  In particular one need never
recover an arbitrary endpoint of an earlier search graph.  The only
exposed ends are the start and the complete transcript.  Any cycles or
isolates in the child graphs create no endpoints.

\paragraph{Step 3. Replace the edges of the relative graph.}
For each relative vertex $v$, let $\tau_v$ be the transcript of the
deterministic algorithm computing \emph{both} its neighbors, including
validity tests.  For outer terminal tags it first checks validity,
including the answer verifier at the sink, and uses the fixed adjacent
dummy label with no oracle calls.  In all other cases the algorithm may
regenerate the relative instance from $x$.  Represent the vertex by
$(v,\tau_v)$ and accept only a complete verified transcript.  Thus there
is exactly one enrichment of each original label.  From it the neighbors'
original labels are available.  Their transcripts still have to be
constructed.

For an arc $v\to w$, attach at $(v,\tau_v)$ a forward computation of
$\tau_w$ by Step~2, retaining $v,\tau_v$.  At $(w,\tau_w)$ attach a
reversed computation of $\tau_v$, retaining $w,\tau_w$.  The two completed
ends are joined by a directed edge, as they carry the same two labels and
transcripts in opposite order.  The tail half is enabled by the verified
outgoing pointer, the head half by the verified incoming pointer.  Their
agreement follows from reciprocity in the relative graph.  Absent edges
have no such halves.  All tests for enabling a half use only the
transcript at its own retained vertex.  This replaces each arc by a
directed connection with no new endpoints.  The two outer terminals have
empty transcripts and retain their prescribed labels.

\paragraph{Step 4. Size and uniformity.}
The local data for each level, including both transcripts, a prefix and
any copy indices, take at most a fixed polynomial $P(n)$ bits, $n=|x|$.
A label contains at most one active child label.  To evaluate both
pointers, the parent checks local data by ordinary transcript
verification.  If inside a child, it computes the two child pointers and
adjusts the canonical terminals using the parent data.  When entering a
child from a prefix it constructs a canonical terminal directly.  No
recursive evaluation is performed for a completed query.  Invalid tags,
prefixes and unused padding are rejected before descent.  Thus for maximum
width $W$ and evaluation time $T$ we can take
\[
  W(n) \le P(n) + W(\floor{\rho n}),
  \qquad
  T(n) \le P_1(n) + C\,T(\floor{\rho n})
\]
for fixed $C$ and a polynomial $P_1$, using monotone bounds.  The first
bound makes the cost of copying or checking padding polynomial in the
second bound.  Both recurrences give polynomial bounds.  Equivalently, a
universal evaluator reads a stack of at most $O(\log n)$ frames and
validates completed calls by their short answers.  Compiling that
evaluator produces uniform ordinary circuits.  This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deterministic}]
Apply Lemma~\ref{lem:substitution} to the relative reduction above, with
$f=\F$ and $\rho=3/4$.  The verifier checks sortedness, primality and
product.  The only answer is the sink carrying the complete list.  For a
composite input any member of the list is a proper divisor, and a prime
input is recognized directly.
\end{proof}

\section{An independent randomized reduction}
\label{sec:randomized}

We now dispense with the zero-free theorem and recursive queries.  We use
the rational lifting idea for modular conics~\cite{PS87,BGH07},
randomizing both coefficients before lifting.  This lets us count primes
in a fixed residue class modulo $8$.

\begin{lemma}
\label{lem:randomized-norm}
Let $N$ be odd and $A,t$ arbitrary units modulo $N$.  In randomized time
polynomial in $n+s$ we can obtain a proper divisor or a solution to
$X^2-AY^2=t \bmod N$, with failure probability at most $2^{-s}$.  The
algorithm is bounded-time and only returns verified answers or failure.
\end{lemma}

\begin{proof}
Work with the homogeneous equation $X^2-AY^2-tZ^2=0$.  Multiply
$X+Z\sqrt{t}$ by a random $r+s_1\sqrt{t}$ of invertible norm $D_1$,
leaving $Y$ unchanged.  This gives an invertible change to coefficient
$A'=AD_1$.  Next multiply the new $X+Y\sqrt{A'}$ by an independently
sampled element of invertible norm $D_2$, leaving the new $Z$ unchanged.
This changes the other coefficient to $t'=tD_2$.  We retain both changes
of variables.

For any unit $h$, the norm from $(R[\sqrt{h}])^\times$ onto $R^\times$ is
surjective.  Modulo an odd prime the algebra is split or a quadratic
field, and both norm maps are onto.  A unit norm can be lifted through the
prime powers by correcting a coordinate where the derivative of $x^2-hy^2$
is a unit.  CRT finishes the proof.  Uniform pairs conditioned on
invertible norm are uniform on the unit group, hence give a uniform norm.
Their acceptance probability is at least $(\varphi(N)/N)^2$, by the local
proportions $(1-1/p)^2$ and $1-1/p^2$.  The $i$th distinct prime is at
least $i+1$, so $\varphi(N)/N\ge 1/(n+1)$ by telescoping.  Sampling the
two units by separate rejection procedures therefore gives independent
uniform $A',t'$ in $R^\times$.  For a single bounded attempt one can
instead try each pair once and count rejection as failure.  Conditional on
the first pair, the second acceptance probability still has the stated
uniform lower bound, and given acceptance its norm is uniform.  Thus the
success probability is bounded below by the uniform-pair estimate times
the two lower bounds, even if the acceptance probabilities vary.

\paragraph{Prime lifts.}
Take $X_0=N^2$, $Y_0=X_0^5$.  Independently lift $A'$ and $t'$ to uniform
integers in their respective classes modulo $N$ in the intervals
$[X_0,2X_0)$ and $[Y_0,2Y_0)$.  With inverse-polynomial probability these
are primes $P,Q$ both $5 \bmod 8$ with $(Q/P)=1$.  To justify the
estimate, let $\cA,\cB$ be the sets of primes $5 \bmod 8$ in the
intervals.  The prime number theorem for the fixed modulus $8$ gives their
respective sizes $\asymp X_0/\log X_0$ and $\asymp Y_0/\log Y_0$.  By
Cauchy--Schwarz,
\[
  \Bigl|\sum_{Q\in\cB}\sum_{P\in\cA}(Q/P)\Bigr|^2
  \le |\cB|\sum_{Y_0\le j<2Y_0}\Bigl|\sum_{P\in\cA}(j/P)\Bigr|^2
  \le |\cB|\bigl(|\cA|Y_0+4|\cA|^2X_0^2\bigr).
\]
For distinct primes the product character has zero sum over its period of
length at most $4X_0^2$.  The right side is $o(|\cA|^2|\cB|^2)$.  Thus a
constant fraction of prime pairs have the desired sign.  When lifting
uniform units each such prime has probability at least $1/(2X_0)$ or
$1/(2Y_0)$ respectively, since there are at most twice the interval
length divided by $N$ choices per residue.  The prime lifts and the sign
can be tested directly.

Quadratic reciprocity gives $(P/Q)=1$.  The symbols $(P,Q)_v$ are then
all positive by~\eqref{eq:hilbert}, positivity and the product formula at
$2$.  Obtain a primitive solution of $X^2-PY^2=QZ^2$ by
Lemma~\ref{lem:rational-conic}.  The prime square roots are easy here
because $2$ is a nonresidue at both primes.  Reduce the vector modulo $N$
and undo both invertible changes.  Its coordinates still generate the unit
ideal, so the affine conversion in Lemma~\ref{lem:modular-norm} works
verbatim.  In particular the case $Z=0 \bmod N$ at the end is harmless.

Uniform samples from a bounded interval can use one binary draw with
rejection, losing at most a factor two per draw.  Only a constant number
is needed per attempt.  The lower bound on success is inverse polynomial,
so a fixed polynomial number of independent attempts gives the claim.
Bounded small inputs can be handled by exhaustive search.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:randomized}]
Fix an input of bit length $n$.  Allocate a common tape for the algorithm
of Lemma~\ref{lem:randomized-norm}, restarting it at the same position
for every invocation.  With error parameter $s+3n+4$, a union bound over
all triples $(M,A,t)$ with $M<2^n$ odd, $M\ge 3$ and $A,t$ units modulo
$M$ makes this algorithm simultaneously correct for all relevant calls
except with probability at most $2^{-s-4}$.  This is needed because the
vertices to be evaluated may depend on the tape.

Use separate random bits to sample parameter rows.  For a fixed odd $M$
with at least two distinct prime divisors, conditional on two independent
uniform units $a,b$, their two square-class columns at any two fixed
distinct prime divisors are independent uniform vectors in $\FF_2^2$.  The
probability of invertibility is $6/16$.  Sampling residues and skipping
rejections or nonunits costs only an inverse polynomial factor as above.
A polynomial number of independent rows makes failure probability at most
$2^{-(s+n+3)}$ for that $M$.  Reuse this bank, with deterministic
interpretation for each $M$.  A union bound over all $M<2^n$ now covers
every possible cofactor.

Run the controller of Section~\ref{sec:elimination} with these rows and
representatives, without oracle calls.  A failed norm invocation deletes
the corresponding partial match, and exhausting a row list without a
factor is an allowed terminal failure.  The graph is legal on every tape.
On the simultaneous success event no terminal failure is possible,
regardless of the answers selected.  The two error bounds sum to less
than $2^{-s}$.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}